\documentclass[11pt]{amsart}
\usepackage{orcidlink}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[svgnames]{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,allcolors=Navy,breaklinks=true,pdftitle={Blocks with exactly three ordinary irreducible characters},pdfauthor={Xiang Fan},pdfkeywords={Brauer blocks, defect groups, Brauer's Problem 21, inertial quotients, Alperin weights, finite groups of Lie type}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{Blocks with exactly three ordinary irreducible characters}
\author[Xiang Fan]{Xiang Fan\\,{\protect\normalsize\orcidlink{0000-0003-2141-6657}}}
\patchcmd{\authors}{\\,}{\,}{}{}
\address{School of Mathematics, Sun Yat-sen University, Guangzhou 510275, China}
\email{fanx8@mail.sysu.edu.cn}

\begin{document}
\begin{abstract}
We prove that a block of a finite group has exactly three ordinary irreducible characters if and only if its defect groups are cyclic of order three. The proof reduces a counterexample to a block with elementary abelian defect groups whose fusion is transitive on nonidentity elements, covering a faithful block of a normal quasisimple subgroup. The ambient group then has exactly three orbits on the ordinary irreducible characters of the covered block. We exploit these constraints using the structure and block theory of finite reductive groups and established cases of the inductive blockwise Alperin weight condition. The argument does not require the general blockwise Alperin weight conjecture.
\end{abstract}
\maketitle

\section{Introduction}

Let \(p\) be a prime, \(B\) a \(p\)-block of a finite group \(G\), and \(D\) a defect group of \(B\). Let \(k(B)\) and \(\ell(B)\) denote the numbers of ordinary irreducible and irreducible Brauer characters of \(B\), respectively. For a block \(c\), let \(e_c\) be its primitive central idempotent in the group algebra under consideration. Brauer's Problem~21 asks whether, for fixed \(k(B)\), only finitely many isomorphism types of \(D\) can occur \cite[Problem~21]{Brauer}. If \(k(B)=1\), then \(D=1\), while Brandt \cite[Theorem~A]{Brandt} showed that \(k(B)=2\) implies \(\lvert D\rvert=2\). We treat the next case.

\begin{theorem}
\label{thm:main}
Let \(p\) be a prime, let \(B\) be a \(p\)-block of a finite group, and let \(D\) be a defect group of \(B\). Then \(k(B)=3\) if and only if \(D\) is cyclic of order three.
\end{theorem}

Write \(C_n\) for a cyclic group of order \(n\) and \(Q_8\) for the quaternion group of order eight. Fix a maximal Brauer pair \((D,B_D)\) of \(B\) as in \cite[\S1.5, p.~10]{SambaleBook}. For abelian \(D\), the \emph{inertial quotient} \(I(B):=N_G(D,B_D)/C_G(D)\) acts faithfully on \(D\), has order prime to \(p\) and controls the fusion of \(B\) on \(D\); in particular, \(B\) is \emph{nilpotent} if and only if \(I(B)=1\) \cite[\S1.5]{SambaleBook}. For nontrivial cyclic \(D\), Dade's formulas \(\ell(B)=e\) and \(k(B)=e+(\lvert D\rvert-1)/e\), where \(e=\lvert I(B)\rvert\), give \(k(B)=3\) exactly when \(\lvert D\rvert=3\) \cite{Dade}, \cite[Theorem~8.6]{SambaleBook}. Since a block of defect zero has one ordinary irreducible character, it suffices to exclude noncyclic \(D\).

For \emph{principal blocks} (those containing the trivial character), the case \(k(B)=3\) is due to Belonogov \cite{Belonogov}; see also \cite[Theorem~4.1]{KS}. Moret\'{o}, Rizo and Schaeffer Fry settled Problem~21 for principal blocks; their general reduction requires an orbit condition that can fail \cite[Theorems~A and C, Remark~5.7]{MRFS}. Local decomposition data alone do not exclude defect group \(C_3^2\) with inertial quotient \(C_8\) or \(Q_8\) \cite[pp.~189--190, 223]{SambaleBook}, \cite[proof of Lemma~13]{ArditoSambale}.

K\"ulshammer, Navarro, Sambale and Tiep \cite[Theorem~4.2]{KNST} proved the assertion when \(B\) and its Brauer correspondent in \(N_G(D)\) (given by Brauer's first main theorem, \cite[\S1.3]{SambaleBook}) have equally many characters of \emph{height zero}, i.e., \(\chi(1)_p=\lvert G:D\rvert_p\), with subscripts denoting \(p\)-parts. A \emph{weight} of \(B\) is a pair \((Q,\psi)\) with \(Q\) a \(p\)-subgroup and \(\psi\) an irreducible character of \(N_G(Q)/Q\) of \emph{defect zero} (its degree has the full \(p\)-part of the group order) whose inflation belongs to a block inducing \(B\). The blockwise Alperin weight conjecture asserts that the number of \(G\)-conjugacy classes of weights of \(B\) equals \(\ell(B)\). Under this conjecture, Hung, Sambale and Tiep classified the pairs \((\lvert D\rvert,\ell(B))\) with \(k(B)-\ell(B)=1\) \cite[Theorem~3.3]{HST}. OpenAI's preprint of 23 September 2026 \cite[Theorem~1.1]{OpenAIWeight} announces a proof of that conjecture; if valid, its Corollary~8.1 and the known case \(\ell(B)=1\) imply Theorem~\ref{thm:main}. We claim no priority over that preprint. Our proof uses established cases of the inductive blockwise Alperin weight condition \cite[Definition~4.1]{SpathBAW}, not the general conjecture or the announced proof.

A block \(B\) of a group \(H\) \emph{covers} a block \(b\) of a normal subgroup if \(e_Be_b\ne0\). Section~\ref{sec:reduction} reduces the problem to a block with elementary abelian defect groups and fusion transitive on their nonidentity elements, covering a \emph{faithful} block (with trivial common kernel of its ordinary characters) of a normal \emph{quasisimple} subgroup (perfect with simple central quotient). Known cases of the inductive condition exclude several types. Section~\ref{sec:classical} treats the remaining classical groups via their natural representations; Section~\ref{sec:large-primes} handles exceptional groups for \(p\geqslant7\) via lattices, and Sections~\ref{sec:quasi}--\ref{sec:seven-eight} handle \(p=3\) via equivariant Jordan decomposition, block classification and diagonal extensions.

\section{Transitive fusion and quasisimple reduction}
\label{sec:reduction}

For a group or block, write \(\operatorname{Irr}\) and \(\operatorname{IBr}\) for its sets of ordinary irreducible characters and irreducible Brauer characters, respectively. We use \(\operatorname{Out}(K):=\operatorname{Aut}(K)/\operatorname{Inn}(K)\) and the standard notation \(O_p(H)\), \(O_{p'}(H)\) and \(Z(H)\) for the largest normal \(p\)-subgroup, the largest normal \(p'\)-subgroup and the centre of \(H\). Write \(D^\#:=D\setminus\{1\}\). We use the block-theoretic conventions of \cite{Navarro,SambaleBook}. A block of a normal subgroup of \(p\)-power index is covered by a unique block \cite[Corollary~9.6]{Navarro}. For a central \(p'\)-subgroup \(U\) of \(G\), the group algebra of \(G/U\) is the summand of that of \(G\) given by \(\lvert U\rvert^{-1}\sum_{u\in U}u\). Each \(p\)-subgroup of \(G/U\) has a unique \(p\)-subgroup lift (the Sylow \(p\)-subgroup of its preimage), and normalizers and centralizers lift. Thus the quotient commutes with Brauer maps \cite[Definition~1.3]{SambaleBook}, preserving defect groups and inertial actions of corresponding blocks. For groups of Lie type, \(q\) denotes the defining prime-power parameter and \(r\) its characteristic. For a positive integer \(a\), write \(v_p(a)\) for its \(p\)-adic valuation and \(a_p,a_{p'}\) for its \(p\)-part and prime-to-\(p\) part, respectively. For a finite abelian group \(A\), the symbols \(A_p,A_{p'}\) denote the subgroups of elements of \(p\)-power and prime-to-\(p\) order. We write \(\Phi_i\) for the \(i\)-th cyclotomic polynomial and \(\operatorname{ord}_p(a)\) for the order of \(a\) modulo \(p\) when \(p\nmid a\).

\begin{lemma}
\label{lem:fusion}
If \(k(B)=3\) and \(D\) is noncyclic, then \(D\) is elementary abelian, \(\ell(B)=2\), and \(I(B)\) acts transitively on \(D^\#\). If \(\lvert D\rvert=p^2\), the action is regular. There is no such block for \(p=2\) or \(5\), or for \(p\equiv7\pmod8\) when the rank of \(D\) is odd.
\end{lemma}

\begin{proof}
H\'{e}thelyi, Kessar, K\"{u}lshammer and Sambale \cite[Corollary~7.2]{HKKS} show that \(D\) is elementary abelian. Their proof, using \cite{KulSmall}, gives \(\ell(B)=2\) in the noncyclic case. Brauer's formula and the description of subsections for abelian defect groups \cite[\S1.6]{SambaleBook} give a unique conjugacy class of nonidentity \(B\)-subsections \((u,b_u)\) (where \((\langle u\rangle,b_u)\) is a \(B\)-Brauer pair), with \(\ell(b_u)=1\) and defect group \(D\). Hence \(I(B)\) acts transitively on \(D^\#\).

For the unique \(\varphi\in\operatorname{IBr}(b_u)\) and each \(\chi_i\in\operatorname{Irr}(B)\), the generalized decomposition numbers at \(u\) \cite[Definition~1.9]{SambaleBook} are \(a_i=\chi_i(u)/\varphi(1)\): any two \(B\)-subsections at \(u\) are conjugate in \(C_G(u)\), so have the same block. Since the nonidentity powers of \(u\) are conjugate, \(\chi_i(u)\) is rational; thus the algebraic integer \(a_i\) is an integer. The Cartan matrix of \(b_u\) (see \cite[p.~7]{SambaleBook}) is \((\lvert D\rvert)\), so orthogonality gives \(\sum_i a_i^2=\lvert D\rvert\). All \(\chi_i\) have height zero by \cite[Theorem~1.1]{KessarMalle}. As \(b_u\) has defect group \(D\) and \(\ell(b_u)=1\), the diagonal entries \(a_i^2\) of its contribution matrix, in the normalization of \cite[p.~14]{SambaleBook}, are units at \(p\) by \cite[Proposition~1.36(i) and Lemma~1.37(i)]{SambaleBook}. Thus \(p\nmid a_i\). Three nonzero squares cannot sum to zero modulo \(2\) or \(5\); nor can three squares sum to seven modulo eight. This excludes \(p=2,5\) and odd rank when \(p\equiv7\pmod8\).

If \(\lvert D\rvert=p^2\), the unique block dominated by \(b_u\) in \(C_G(u)/\langle u\rangle\) has cyclic defect \(D/\langle u\rangle\) \cite[Theorem~9.10]{Navarro}. Since \(D\) is abelian, \(\langle u\rangle\) is fully centralized in the fusion system of \(B\). By \cite[Lemma~3]{SambaleIV}, the quotient block has the quotient fusion system of \(b_u\), and its inertial quotient is the image of \(C_{I(B)}(u)\) on \(D/\langle u\rangle\). This action is faithful, since its kernel in \(\operatorname{Aut}(D)\) fixing \(u\) is a \(p\)-group. The central \(p\)-quotient preserves simple modules, so Dade's formula gives \(\ell(b_u)=\lvert C_{I(B)}(u)\rvert=1\), proving regularity.
\end{proof}

\begin{lemma}
\label{lem:reduction}
If the forward implication of Theorem~\ref{thm:main} fails, there are a finite group \(H\), a normal quasisimple subgroup \(K\), and blocks \(B\) of \(H\) and \(b\) of \(K\), with \(k(B)=3\) and \([H:O_{p'}(Z(H))]\) minimal among counterexamples, satisfying the following properties.
\begin{enumerate}
\renewcommand{\labelenumi}{\textit{(\theenumi)}}
\item \(B\) covers \(b\), both have the same defect group \(D\), and \(D\) is noncyclic elementary abelian for an odd prime \(p\ne5\).
\item \(C_H(K)=Z(H)\) is a cyclic \(p'\)-group, \(p\nmid[H:K]\), and \(b\) is faithful and not nilpotent. If \(b\) is principal, then \(K\) is simple, \(p\geqslant7\) and \(H/K\) is nonabelian.
\item \(I(B)\) acts transitively on \(D^\#\), and regularly if \(\lvert D\rvert=p^2\). The characters in \(\operatorname{Irr}(b)\) have at least two distinct degrees and form exactly three \(H\)-orbits, each of length prime to \(p\) and the intersection of \(\operatorname{Irr}(b)\) with an \(\operatorname{Aut}(K)\)-orbit.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a counterexample minimizing \(i(H):=[H:O_{p'}(Z(H))]\). The Fong--Reynolds reduction in \cite[proof of Proposition~6.1, (FR)]{AnEaton} strictly decreases this index for a noninvariant covered block, preserving the defect group up to isomorphism and the character count. Thus all covered blocks of normal subgroups are \(H\)-invariant. The \(I(B)\)-invariant subgroup \(O_p(H)\leq D\) is \(1\) or \(D\) by Lemma~\ref{lem:fusion}, and \cite[Theorem~4.1]{KNST} excludes the latter. Put \(Z=Z(H)\), a \(p'\)-group. If \(N\lhd H\), \(N\nleq Z\), has a nilpotent covered block, put \(T=ZN\) and \(P=D\cap T\). The K\"ulshammer--Puig reduction \cite[proof of Proposition~6.1, (KP)]{AnEaton} produces a counterexample on a group \(Y\) with \(i(Y)\leqslant[H:T]\lvert P\rvert\leqslant[H:Z]=i(H)\). As \(ZP\leq T\) and \(Z\cap P=1\), minimality forces equality and \(T=Z\times P\). Its unique Sylow \(p\)-subgroup \(P\) is then normal in \(H\), whence \(P=1\), contrary to \(N\nleq Z\). By Kn\"orr's theorem \cite[Theorem~9.26]{Navarro}, the unique covered block of each normal subgroup \(N\) has defect group \(D\cap N\). For \(N\nleq Z\) this block is not nilpotent, so \(D\cap N\ne1\). The intersection \(D\cap N\) is \(I(B)\)-invariant, so transitivity gives \(D\leq N\); in particular \(O_{p'}(H)=Z\).

As in \cite[proof of Theorem~1.2]{HKKS}, the largest normal nilpotent subgroup is \(Z\). The central product \(E(H)\) of the components (subnormal quasisimple subgroups) is nontrivial, since \(C_H(ZE(H))\leq ZE(H)\). Hence \(D\leq E(H)\). Writing \(K_i\) for the components, we have \(D=\prod_i(D\cap K_i)\) by \cite[Corollary~2.9]{MNST}. Conjugation by \(H\) preserves the number of nonidentity coordinates in \(E(H)/Z(E(H))\). The normal abelian subgroup \(Z(E(H))\) lies in \(O_{p'}(H)=Z\), since \(O_p(H)=1\). Transitivity thus forces exactly one nontrivial intersection, say with \(K\). All \(H\)-conjugates of \(D\) are conjugate in \(E(H)\) by invariance of its covered block; as \(E(H)\) normalizes every component, \(K\lhd H\). The normal subgroup \(C_H(K)\) satisfies \(C_H(K)\cap D\leq Z(K)\leq Z\), so \(C_H(K)=Z\) by the preceding argument. Thus \(K\) is the only component, and its covered block \(b\) is not nilpotent and has defect group \(D\).

Perfectness of \(K\) gives an embedding of \(H/(KZ)\) into \(\operatorname{Out}(K/Z(K))\), so \(H/K\) is solvable by Schreier's theorem. For a chief factor \(N/M\) of \(p\)-power order above \(K\), both covered blocks have defect group \(D\). The block of \(M\) is invariant with a unique covering block in \(N\), so Fong's theorem \cite[Theorem~9.17]{Navarro} would give \(\lvert N:M\rvert_p=1\), a contradiction. Thus \(p\nmid[H:K]\). Factor out the kernel \(U\leq Z\) of the linear character of \(Z\) lying under every ordinary character in \(B\). As \(U\cap K\) acts trivially on \(b\), both blocks descend, retaining their character counts, defect groups and inertial actions. If \([h,K]\leq U\), the commutator map \(K\to U\) is trivial by perfectness and centrality of \(U\). Thus \(C_{H/U}(KU/U)=Z/U=Z(H/U)\). Retaining the notation, the central character of \(B\) is faithful on \(Z\), which is therefore cyclic. Since \(b\) has positive defect, it contains a nontrivial character with central kernel; faithfulness on \(Z(K)\) makes \(b\) faithful. The index is unchanged since \([H/U:Z/U]=[H:Z]\); invariance of \(b\) and \(p\nmid[H:K]\) are retained.

Every ordinary irreducible character of \(b\) occurs in a restriction of a character of \(B\) \cite[Theorem~9.4]{Navarro}, giving at most three \(H\)-orbits. Since \(b\) is not nilpotent, it has at least two distinct character degrees \cite[Theorem~1.5]{KessarMalle}, and by \cite[Theorem~B]{MNST} its ordinary characters meet at least three \(\operatorname{Aut}(K)\)-orbits. Consequently the three \(H\)-orbits are precisely the intersections of \(\operatorname{Irr}(b)\) with the \(\operatorname{Aut}(K)\)-orbits it meets. Their lengths divide \([H:K]\), a \(p'\)-number.

If \(b\) is principal, faithfulness makes \(K\) simple, and \(D\) is a noncyclic Sylow \(p\)-subgroup. If \(H/K\) were abelian, a character of \(B\) above \(1_K\) would be linear, and twisting by its inverse would give a principal block with three ordinary characters and noncyclic defect, contrary to \cite[Theorem~4.1]{KS}. In particular, cyclic \(\operatorname{Out}(K)\) is impossible in the principal case: \(H/(KZ)\) is then cyclic and \(KZ/K\) is central in \(H/K\), making \(H/K\) abelian. For \(p=3\), we have \(\lvert D\rvert\geqslant9\); applying \cite[Theorem~2.1]{HSFV6} to \(H/Z\leq\operatorname{Aut}(K)\) gives at least three orbits on the nontrivial characters of \(b\), again a contradiction.
\end{proof}

Fix \(H,K,B,b,D\) as in Lemma~\ref{lem:reduction}. By \cite[Proposition~5.1 and Theorem~5.2]{MRFS}, also for principal \(b\), the simple quotient is neither alternating nor sporadic, has no exceptional Schur multiplier, and is none of \({}^2F_4(2)'\), \(G_2(2)'\), \({}^2G_2(3)'\). We take compatible defect groups and Brauer pairs throughout. If \(b_D\) is a block of \(C_K(D)\) covered by \(B_D\), then \((D,b_D)\) is a maximal \(b\)-Brauer pair: the Brauer map \(\operatorname{Br}_D\) applied to \(e_Be_b=e_B\) gives \(\operatorname{Br}_D(e_b)e_{B_D}=e_{B_D}\). Since \(e_{B_D}e_{b_D}\ne0\) and \(e_{b_D}\) is primitive central in the group algebra of \(C_K(D)\), we have \(\operatorname{Br}_D(e_b)e_{b_D}=e_{b_D}\). The same argument applies to any intermediate normal subgroup.

\begin{lemma}
\label{lem:weight-transfer}
If \(K/Z(K)\) satisfies the inductive blockwise Alperin weight condition at \(p\), then \(\ell(B)=\ell(c_H)\), where \(c_H\) is the Brauer correspondent of \(B\) in \(N_H(D)\). In particular, the blockwise Alperin weight conjecture holds for \(B\).
\end{lemma}

\begin{proof}
Put \(M=N_H(D)\), \(L=N_K(D)\), and let \(c_H,c_K\) be the Brauer correspondents of \(B,b\) in \(M,L\), respectively. Invariance of \(b\) gives \(H=KM\). The Harris--Kn\"orr correspondence \cite[Theorem~9.28]{Navarro} identifies the blocks of \(M\) covering \(c_K\) with the blocks of \(H\) covering \(b\), preserving defect groups; in particular, \(c_H\) covers \(c_K\). For a block \(c\) of \(X\) with normal abelian defect group \(D\), each Brauer character of \(c\) factors through \(X/D\). Every ordinary character of a dominated block of \(X/D\) inflates to a height-zero character of \(c\), with degree having \(p\)-part \(\lvert X:D\rvert_p\). Thus each dominated block has defect zero, with one ordinary and one Brauer character.

By \cite[Proposition~2.6]{AHL}, every weight of \(b\) has first component conjugate to \(D\). Sp\"{a}th's equivariant correspondence \cite[Proposition~4.6]{SpathBAW} therefore gives an \(M\)-equivariant bijection \(\theta\mapsto\theta'\) from \(\operatorname{IBr}(b)\) to \(\operatorname{IBr}(c_K)\), by taking the Brauer restrictions of the inflated defect-zero characters of \(L/D\) in \(c_K\). By Lemma~\ref{lem:reduction}, \(K\lhd H\), \(Z(K)=K\cap Z(H)\), and the faithful central character of \(b\) remains faithful after reduction since \(Z(K)\) has \(p'\)-order. Thus for each \(M\)-orbit representative \(\theta\), \cite[Corollary~4.7]{SpathBAW} gives a bijection between \(\operatorname{IBr}(H_\theta\mid\theta)\) and \(\operatorname{IBr}(M_{\theta'}\mid\theta')\) under which the block of each former character is induced from the block of its image. Equivariance gives \(M_{\theta'}=M_\theta\), and Clifford correspondence then yields a bijection between the Brauer characters of \(H\) over \(b\) and those of \(M\) over \(c_K\). By \cite[Lemma~3.5]{SpathBAW} and transitivity of block induction, this character bijection respects the Harris--Kn\"orr correspondence. Thus the bijection restricts to \(\operatorname{IBr}(B)\) and \(\operatorname{IBr}(c_H)\). Since all weights of \(B\) have first component conjugate to \(D\), their number up to conjugacy is \(\ell(c_H)=\ell(B)\).
\end{proof}

If \(B\) satisfies the blockwise Alperin weight conjecture, \cite[Theorem~3.3]{HST}, applied to \(k(B)-\ell(B)=1\), gives \(\ell(B)=\lvert D\rvert-1\) in the case \(n=1\) of that theorem. Its bound for \(n>1\) exceeds \(p-1\geqslant2\), and none of its exceptional values is two. Thus \(\ell(B)=2\) forces \(\lvert D\rvert=3\). By Lemma~\ref{lem:weight-transfer}, \(K/Z(K)\) cannot satisfy the inductive condition at \(p\).

By \cite[Theorem~C]{SpathBAW}, we may assume \(p\ne r\). For Suzuki and Ree groups, \cite[Proposition~5.4]{MRFS} now excludes nonprincipal \(b\), while their cyclic outer automorphism groups exclude principal \(b\) by Lemma~\ref{lem:reduction}. The established inductive conditions for \(G_2(q)\) with \(q\geqslant5\) and \({}^3D_4(q)\) \cite[Theorems~A and B, Remark~2.7]{Schulte}, \(F_4(q)\) \cite[Theorem~8.17]{AHL}, and \(\operatorname{PSp}_4(q)\) \cite[Introduction and Theorem~1.1]{BroughSchaefferFry} also exclude all these types.

\begin{samepage}
\begin{lemma}
\label{lem:local-action}
Let \(J_0\) be the image of \(N_H(D,b_D)\) on \(D\). Then \(J_0\) has \(p'\)-order, contains \(I(B)\), and has \(I(b)\) as a normal subgroup, with \(J_0/I(b)\) a quotient of a subgroup of \(H/(KZ(H))\).
\end{lemma}

\begin{proof}
The blocks of \(C_K(D)\) covered by \(B_D\) are conjugate in \(C_H(D)\). Thus every element of \(I(B)\) has a representative stabilizing \(b_D\), and \(I(B)\leq J_0\). The subgroup \(N_H(D,b_D)\cap K\), normal in \(N_H(D,b_D)\), induces \(I(b)\) on \(D\); since \(Z(H)\) centralizes \(D\), \(J_0/I(b)\) is a quotient of a subgroup of \(H/(KZ(H))\). Thus \(J_0\) has \(p'\)-order.
\end{proof}
\end{samepage}

\begin{lemma}
\label{lem:cyclic-quotient}
Let \(p\) be odd, let \(N\lhd Y\) with cyclic quotient, and let \(d\) be a block of \(N\) with abelian defect group \(D_d\) and stabilizer \(Y_d\). If a Sylow \(p\)-subgroup of \(Y_d/N\) fixes \(\operatorname{Irr}(d)\) pointwise, every block of \(Y\) covering \(d\) has abelian defect groups.
\end{lemma}

\begin{proof}
For \(\theta\in\operatorname{Irr}(d)\), the stabilizer \(Y_\theta\leq Y_d\) has index prime to \(p\) in \(Y_d\), and \(\theta\) extends to \(Y_\theta\) because \(Y/N\) is cyclic. By Clifford theory and the height-zero theorem, every character \(\chi\) in a covering block has \(\chi(1)_p=\lvert Y:Y_d\rvert_p\lvert N:D_d\rvert_p\). Each block contains a height-zero character, so all its characters have height zero. The defect groups are abelian by \cite[Theorem~A]{MNST}.
\end{proof}

\begin{lemma}
\label{lem:outer-action}
If \(A\lhd\operatorname{Out}(K)\) is a \(p\)-group, its stabilizer of \(b\) fixes \(\operatorname{Irr}(b)\) pointwise.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:reduction}, the stabilizer \(A_b\) preserves each \(H\)-orbit on \(\operatorname{Irr}(b)\). Since \(H\) normalizes \(A_b\), the \(A_b\)-orbits within any \(H\)-orbit have equal lengths, powers of \(p\) dividing the \(H\)-orbit length, which is prime to \(p\). Hence every \(A_b\)-orbit is a singleton.
\end{proof}

We use Lemma~\ref{lem:outer-action} for the \(p\)-part of the group of \emph{outer diagonal automorphisms}, the image of the corresponding finite adjoint group in \(\operatorname{Out}(K)\); in types \(A\) and \(E_6\) this subgroup is cyclic and normal \cite[3.2--3.6]{SteinbergAut}.

Call a subgroup of an algebraic group \emph{toral} if it is contained in a torus.

\begin{lemma}
\label{lem:quadratic}
A quadratic form on an \(\mathbb F_p\)-space of dimension at least two, for odd \(p\), vanishes identically if its square class (including zero) is constant off the origin.
\end{lemma}

\begin{proof}
If the form is nonzero, the hypothesis makes it anisotropic. On any plane it is equivalent to a scalar multiple of the norm from \(\mathbb F_{p^2}\), which represents every nonzero scalar, a contradiction.
\end{proof}

\section{Classical groups}
\label{sec:classical}

\subsection{Linear and unitary groups}
Let \(G=\operatorname{GL}_n^\eta(q)\), \(L=\operatorname{SL}_n^\eta(q)\) (\(\eta=1\) for linear and \(\eta=-1\) for unitary groups), and \(K=L/Z_1\). Choose a block of \(G\) covering the lift of \(b\) to \(L\). For a compatible defect group \(P\), put \(P_0=P\cap L\) and \(Z_0=(Z_1)_p\), so that \(D=P_0/Z_0\). Since \(Z(K)\) is a \(p'\)-group, \(Z_0=Z(L)_p\). The inverse image of \(D\) in \(L\) has a unique Sylow \(p\)-subgroup \(P_0\). The inner-diagonal, field and inverse-transpose lifts of automorphisms normalizing \(D\) preserve \(P_0\) and \(Z_0\) \cite[\S3]{SteinbergAut}.

If \(p\nmid q-\eta\), then \(P=P_0\) since \([G:L]=q-\eta\); it is the unique \(p\)-subgroup lifting \(D\). As an abelian defect group, it satisfies \(O_p(C_G(P))=P\). Grouping the common eigenspaces over the algebraic closure by the orbits of their characters under \(\lambda\mapsto\lambda^{\eta q}\) gives centralizer factors \(\operatorname{GL}_m^{\eta^e}(q^e)\) for nontrivial orbits of length \(e=\operatorname{ord}_p(\eta q)\) (combining paired summands in the unitary case). The product of their cyclic central \(p\)-subgroups equals \(P\), since \(P\) acts by scalars on each factor and \(O_p(C_G(P))=P\). Multiplying a nonidentity element on one summand by one on another strictly increases the rank of \(x-1\), which the standard automorphisms preserve, contrary to transitivity.

Now suppose \(p\mid q-\eta\), and put \(a=v_p(q-\eta)\). By \cite[\S3.A--B, (3.4) and (3.6)]{BroueTypeA}, \(P\) is a Sylow \(p\)-subgroup of \(C_G(s)\) for a semisimple \(p'\)-element \(s\) of \(G\): the multiplicative orders in the block parametrization are all one, so the Young diagrams, which have no hooks of length one, are empty. An eigenvalue orbit of \(s\) of length \(d\) under \(\lambda\mapsto\lambda^{\eta q}\), with multiplicity \(w\), gives a naturally embedded factor \(\operatorname{GL}_w^{\eta^d}(q^d)\) of \(C_G(s)\). In each factor take the product of \(w\) cyclic groups of order \(p^{a+v_p(d)}\), extended by a Sylow \(p\)-subgroup of \(S_w\); its order \(p^{w(a+v_p(d))+v_p(w!)}\) is the full \(p\)-part. A generator on one summand has eigenvalues \(x^{(\eta q)^i}\) for \(0\leqslant i<d\), hence determinant \(x^{1+\eta q+\cdots+(\eta q)^{d-1}}\). Since \(v_p((\eta q)^d-1)=a+v_p(d)\), each cyclic factor maps onto the determinant group of order \(p^a\), and its subgroup of order \(p\) acts by scalars.

Denote the cyclic factors by \(T_1,\ldots,T_t\), on summands of dimensions \(d_1,\ldots,d_t\). We show that \(P\) is abelian. The chosen block of \(G\) is trivial on \((Z_1)_{p'}\), since it covers the lift of \(b\), and gives a block of \(Y=G/Z_1\) with defect group \(P/Z_0\) covering \(b\) \cite[Theorems~9.9(c) and 9.10]{Navarro}. The quotient \(Y/K\) is cyclic, and the Sylow \(p\)-subgroup of \(Y_b/K\) acts through outer diagonal automorphisms. Lemmas~\ref{lem:outer-action} and~\ref{lem:cyclic-quotient} give \([P,P]\leq Z_0\). A \(p\)-cycle of equal summands would have a commutator with a factor generator nontrivial on exactly two summands and trivial on a third, contrary to the fact that \(Z_0\) consists of scalars. Hence \(P=\prod_i T_i\).

Since \(D\) is noncyclic, \(P_0\) is noncyclic and \(t\geqslant2\). The characteristic subgroup \(U=\{x\in P_0:x^p=1\}\) is not contained in the cyclic group \(Z_0\). Its image in \(D\) is \(I(B)\)-invariant by the lifting property, so \(P_0=UZ_0\). In particular \(P_0/U\) is cyclic and \(\exp(P_0)\mid p^a\), as \(\lvert Z_0\rvert\leqslant p^a\). Cancelling the determinant in a second factor makes each projection \(P_0\to T_i\) surjective. Thus \(\lvert T_i\rvert=p^a\), so \(p\nmid d_i\) and \(P_0\cong C_{p^a}^{t-1}\), with \(t\geqslant3\). As \(P_0/U\cong C_{p^{a-1}}^{t-1}\) is cyclic, \(a=1\).

Now \(P_0\) identifies with \(V=\{(x_i)\in\mathbb F_p^t:\sum_i d_i x_i=0\}\), and \(D\cong V/(V\cap\langle(1,\ldots,1)\rangle)\), so \(j=\dim D\) is \(t-1\) or \(t-2\). The coordinate restrictions to \(V\) are distinct linear forms, since \(t\geqslant3\) and every \(d_i\) is nonzero modulo \(p\). Their pairwise differences induce nonzero forms on \(D\). Automorphisms normalizing \(D\) permute their kernels (field and inverse-transpose maps multiply the exponents of the eigenvalues by scalars). Thus \(I(B)\) preserves the multiset of kernels. It is transitive on hyperplanes: an element fixes equally many vectors of \(D\) and its dual, so the two actions have equally many orbits. Hence
\[
 1+p+\cdots+p^{j-1}\mid\binom{t}{2}.
\]
For \(j\geqslant3\), the left side exceeds \(\binom{j+2}{2}\); for \(j=2\), \(p+1\) divides neither three nor six, since \(p\ne5\). This is impossible.

\subsection{Symplectic and orthogonal groups}

Lift \(D\) to the simply connected covering group, and in the orthogonal case project from the spin group to its image in the natural special orthogonal group (also for half-spin quotients). All the central kernels here are \(2\)-groups, so the odd-order lifts are unique. The maximal Brauer pair gives \(O_p(C_K(D))=D\), and this equality passes to the natural image through these central \(p'\)-quotients. Grouping the common eigenspaces over the algebraic closure by inversion and Frobenius on their characters gives nondegenerate summands. The central \(p\)-subgroups on the nontrivial summands act independently and lie in the centralizer's normal \(p\)-subgroup. In the orthogonal case they belong to the derived natural group because the index in the special orthogonal group is a power of two. Conversely, \(D\) acts by the corresponding field scalars and is the product of these cyclic groups. Multiplying a nonidentity element on one summand by one on another strictly increases the rank of \(x-1\). Inner-diagonal, field and graph automorphisms preserve this rank, except for the extra diagram symmetries in split type \(D_4\), which we treat separately.

For split type \(D_4\), the torus coordinates of \(D\) lie in \(\mathbb{F}_p^4\) with quadratic form \(Q(x)=\sum_i x_i^2\). The Weyl group and triality preserve this form, and field automorphisms act, up to conjugacy, by scalars. By Lemma~\ref{lem:quadratic}, \(D\) is \emph{totally singular}, that is, \(Q\) vanishes on \(D\), hence \(D\) is a plane with \(D^\perp=D\). The two independent cyclic factors from the natural module have disjoint coordinate supports, each of size at least two by singularity. Thus both have size two and \(-1\) is a square modulo \(p\). No root of \(D_4\) vanishes identically on \(D\), since its squared length is two. Each of the 24 roots therefore vanishes on one of the \(p+1\) lines of \(D\). Transitivity gives the same (even) number of roots on each line, so \(p+1\mid12\). Of these odd primes, only \(p=5\) admits \(-1\) as a square, and Lemma~\ref{lem:fusion} excludes it.

\section{Exceptional groups}
\label{sec:three-two}

The remaining types are \(E_6,{}^2E_6,E_7,E_8\) with \(p\ne r\). Write algebraic groups in boldface and \(F\) for the defining Frobenius. For a torus \(\mathbf T\), its \emph{cocharacter lattice} \(Y(\mathbf T):=\operatorname{Hom}(\mathbb G_m,\mathbf T)\) consists of algebraic homomorphisms from the multiplicative group.

For a simple algebraic group \(\mathbf G\), let \(V=\operatorname{Lie}(\mathbf G)\) have dimension \(n\), and let \(D\cong C_p^j\), \(j\geqslant2\), be a noncentral subgroup with \(\dim V^u=c\) for every \(u\in D^\#\). Put \(c_0=\dim V^D\). Since \(p\ne r\), \(V\) under the adjoint action is a sum of common eigenspaces for \(D\). Each nontrivial linear constituent contributes \(p^{j-1}(p-1)\) to \(\sum_{u\in D^\#}(n-\dim V^u)\), counted with multiplicity. Thus \((p^j-1)(n-c)=p^{j-1}(p-1)(n-c_0)\), so \(p^{j-1}\mid n-c\). Hence
\begin{equation}
\label{eq:fixed-dim}
 a=\frac{n-c}{p^{j-1}},\qquad n-c_0=a\frac{p^j-1}{p-1}.
\end{equation}
Here \(a\) is a positive even integer: noncentrality gives \(n-c>0\), and opposite roots in a maximal torus containing \(u\) give \(2\mid n-c\). For toral \(D\), let \(\Phi\) be the root system and \(m,m_0\) the numbers of roots trivial on \(u\in D^\#\) and on \(D\), respectively. Then \(n-c=\lvert\Phi\rvert-m\) and \(n-c_0=\lvert\Phi\rvert-m_0\). Thus \((\lvert\Phi\rvert-m_0)/2\) is a positive multiple of \((p^j-1)/(p-1)\), and for \(j=2\), \((p+1)m=\lvert\Phi\rvert+p m_0\).

\subsection{\texorpdfstring{Primes \(p\geqslant7\)}{Primes p>=7}}
\label{sec:large-primes}

Write \(K=\mathbf G^F/Z_0\) with \(\mathbf G\) simply connected and \(Z_0\) central of \(p'\)-order. Inflate \(b\) and lift \(D\) through this quotient. Since \(p\geqslant7\) is a \emph{good} prime for \(\mathbf G\) (it divides no coefficient of the highest root) and \(D\) is abelian, \cite[Definition~7.10 and Theorem~7.12(a)]{KessarMalle} gives
\[
 \mathbf M=C_{\mathbf G}(D),\qquad D=Z(\mathbf M)^F_p,
\]
where \(\mathbf M\) is an \(F\)-stable \emph{Levi subgroup} (a Levi factor of a parabolic subgroup of \(\mathbf G\)). Choose an \(F\)-stable maximal torus \(\mathbf T\) of \(\mathbf M\), put \(Y=Y(\mathbf T)\), and identify \(\mathbf T[p]\) with \(Y/pY\) by a primitive \(p\)-th root of unity. Write \(\Phi,W\) for the ambient root system and Weyl group. Transitivity makes the \(r\)-parts \(q^{m/2}\) of the centralizer orders constant on \(D^\#\). By \eqref{eq:fixed-dim}, \((p^j-1)/(p-1)\leqslant120\) for \(j=\operatorname{rank}D\). The only possibility with \(j\geqslant3\) is \((p,j)=(7,3)\), excluded by Lemma~\ref{lem:fusion}; hence \(j=2\).

The automorphisms inducing \(I(B)\) lift to inner-diagonal, field and ordinary graph maps commuting with \(F\) \cite[3.2--3.6]{SteinbergAut}. Adjusting by \(C_{\mathbf G}(D)\) to preserve \(\mathbf T\), their action on \(Y\) has the form \(r^a h\), with \(r^a\) a field power and \(h\) an integral isometry (the \(E_6\) graph map is minus the longest Weyl element). We may take \(a\geqslant0\) on finite points; the scalar is a unit modulo \(p\), not necessarily over \(\mathbb Z\). Thus the Weyl-invariant quadratic form has constant square class on \(D^\#\), making \(D\) totally singular by Lemma~\ref{lem:quadratic}.

Put \(\mathbf U=Z^\circ(\mathbf M)\). The simple roots of the Levi \(\mathbf M\) are part of a base of \(\Phi\), so the torsion of the character lattice modulo the Levi root lattice embeds in its quotient by the ambient root lattice, of order at most three. Thus \(Z(\mathbf M)/\mathbf U\) has \(p'\)-order and \(D=(\mathbf U^F)_p\). Likewise the simple coroots of \(\mathbf M\) form part of a basis of \(Y\). Their span \(V_0\) modulo \(p\) has radical of dimension at most one by the Cartan determinants of the root systems (only an \(A_6\) factor at \(p=7\) can be singular). As the ambient form is nondegenerate and \(Y(\mathbf U)/pY(\mathbf U)=V_0^\perp\), the latter has radical of dimension at most one.

On \(Y\) write \(F=\eta qw\) with \(w\in W\), where \(\eta=-1\) for twisted \(E_6\) and \(+1\) otherwise. Put \(d=\operatorname{ord}_p(\eta q)\). As \(w^d\) fixes \(D\) pointwise, it has a representative in \(C_{\mathbf G}(D)\) and acts trivially on \(\mathbf U\). Thus \(w\) on \(Y(\mathbf U)\) has order \(d\), with \((\eta q)^{-1}\)-eigenspace modulo \(p\) equal to \(D\). If the eigenvalue were \(\pm1\), its eigenspace \(D\) would be orthogonal to all other eigenspaces of the \(p'\)-order isometry. Since \(D\) is totally singular, it would lie in the radical of \(Y(\mathbf U)/pY(\mathbf U)\), of dimension at most one.

Thus \(d>2\). Put \(Y_U=Y(\mathbf U)\) and \(V_d=\ker\Phi_d(w)\subseteq Y_U\otimes_{\mathbb Z}\mathbb Q\). As \(d\mid p-1\), the primitive \(d\)-th roots have the same multiplicity two as their reductions, so \(\dim_{\mathbb Q}V_d=2\varphi(d)\leqslant8\), where \(\varphi\) is Euler's totient function. On \(Y_U\), the maps \(r^a h\) commute with \(F=\eta qw\), since the adjustment by \(C_{\mathbf G}(D)\) is trivial on \(\mathbf U\). Hence the integral isometries \(h\) commute with \(w\), and \(r^a\) is a unit on the \(p\)-adic lattice. Let \(J\) be the image of the finite group of lattice isometries commuting with \(w\) on \(V_d\), viewed as a two-dimensional space over \(\mathbb Q(\zeta_d)\) with \(\zeta_d\) acting as \(w\).

Write \(\mathbb Z_p,\mathbb Q_p\) for the \(p\)-adic integers and their fraction field. For the \(d\)-th root \(\omega\in\mathbb Z_p\) lifting \((\eta q)^{-1}\bmod p\), the summand \(Y_\omega=\ker(w-\omega)\) of \(\mathbb Z_p\otimes_{\mathbb Z}Y_U\) has rank two, reduction \(D\), and rationalization \(V_d\otimes_{\mathbb Q(\zeta_d)}\mathbb Q_p\) via \(\zeta_d\mapsto\omega\). The group \(J\) preserves \(Y_\omega\), and its scalar matrices act by units. Thus its projective image \(P\) maps (not necessarily injectively) to \(\operatorname{PGL}(D)\), with image containing the projective image of \(I(B)\).

By transitivity on lines, \(p+1\mid\lvert P\rvert\). Sylow subgroups of \(P\) for odd primes are cyclic: a central element of odd prime order has a torus as its centralizer in \(\operatorname{PGL}_2(\mathbb C)\). For each odd prime power \(n>1\) dividing \(p+1\), an element of order \(n\) in \(P\) lifts to a matrix in \(J\) with an eigenvalue of order divisible by \(n\). Hence \([\mathbb Q(\zeta_d,\zeta_n):\mathbb Q(\zeta_d)]=\varphi(n)\leqslant2\), since \(\gcd(n,d)=1\), so \(n=3\). Thus \((p+1)_{2'}\mid3\); if \(4\mid d\), then \(p\equiv1\pmod4\) and \(p+1\mid6\), impossible.

For \(4\nmid d\), primitive fourth and eighth roots of unity have degrees two and four over \(\mathbb Q(\zeta_d)\). Hence a \(2\)-element of \(J\) has eigenvalues in \(\{1,-1,i,-i\}\), with \(i,-i\) occurring together if at all, and projective order dividing two. Taking \(2\)-parts of lifts gives the same bound in \(P\) and its reduction. The Sylow \(2\)-subgroups of \(P\) are therefore elementary abelian of order at most four (the centralizer of a projective involution has a torus of index two). Thus \(p+1\mid12\), giving \(p=11\), \(d=5,10\). The dimension bound forces \(E_8\) and \(\mathbf U=\mathbf T\). Here \(T=\mathbf T^F\) has odd order \(\Phi_d(q)^2\) and \(T_p=D\).

The outer automorphism group of \(E_8(q)\) is cyclic \cite[3.2--3.6]{SteinbergAut}, so \(b\) is nonprincipal by Lemma~\ref{lem:reduction}. A Sylow \(2\)-subgroup \(S\) of \(I(B)\) has order eight and unique involution \(-I_D\), since the action on the \(11^2-1\) nonzero vectors is regular. If \(S\) were cyclic, its projective image would have order four (its scalar subgroup has order two), a contradiction. Thus \(S\cong Q_8\), so \(-I_D\in S'\leq I(b)\), as \(J_0/I(b)\) is abelian by Lemma~\ref{lem:local-action}. Since \(C_{\mathbf G}(D)=\mathbf T\), \(N_K(D)\) preserves \(\mathbf T\) and the pointwise Weyl stabilizer of \(D\) is trivial. A representative of \(-I_D\) in \(N_K(D,b_D)\) therefore inverts \(T\), as \(-1\in W\). As \(T\) has odd order, the linear character of \(T_{p'}\) specifying \(b_D\) must be trivial, so \(b\) is principal by Brauer's third main theorem, a contradiction.

\subsection{\texorpdfstring{Reduction to quasi-isolated blocks at \(p=3\)}{Reduction to quasi-isolated blocks at p=3}}
\label{sec:quasi}

We may now assume \(p=3\). Write \(G_0=\mathbf G^F\) with \(\mathbf G\) simply connected and \(K=G_0/Z_0\) for a central subgroup \(Z_0\). Let \((\mathbf G^*,F)\) be dual to \((\mathbf G,F)\) (interchanging the character and cocharacter lattices and the roots and coroots; see \cite[Definitions~11.1.10 and 11.1.12]{DigneMichel}). The block \(b_0\) dominating \(b\) belongs to a union of rational Lusztig series \(\mathcal E_p(G_0,s)=\bigcup_t\mathcal E(G_0,st)\), where \(s\in\mathbf G^{*F}\) is semisimple of \(p'\)-order and \(t\) runs over the \(p\)-elements of \(C_{\mathbf G^*}(s)^F\); the rational series are indexed by conjugacy classes in \(\mathbf G^{*F}\) \cite[Definition~12.4.3]{DigneMichel}. Write \(e\) for the idempotent of this union of series over the complete discrete valuation ring \(\mathcal O\) of a splitting \(p\)-modular system, with fraction field of characteristic zero and algebraically closed residue field \(k\) of characteristic \(p\). See \cite[\S1.1, Remark~2.16 and \S4.2]{RuhstorferJordan}; the cohomology bimodules and their equivalences extend from a sufficiently large finite modular system by flat scalar extension to \(\mathcal O\).

Suppose \(C(s):=C_{\mathbf G^*}(s)^\circ C_{\mathbf G^*}(s)^F\) lies in a proper Levi subgroup. Choose \(\mathbf L\), dual to a minimal Levi containing \(C(s)\), with idempotent \(f\) as in \cite[Proposition~4.6]{RuhstorferJordan}, and put \(L=\mathbf L^F\). Let \(V_1\leq\operatorname{Aut}(K)\) be the image of the stabilizer of \((\mathbf L,f)\) in the group generated by the usual inner-diagonal, field and graph maps on algebraic points commuting with \(F\). For a representative involving inverse Frobenius powers, composition with a sufficiently large positive power of \(F\) gives a bijective morphism with the same finite-point action. The kernel of the action on \(K\) is generated by \(F\) \cite[3.2--3.6]{SteinbergAut}: the inner-diagonal action is faithful, and for \(q=r^a\) the field exponent is taken modulo \(a\) in split types (with the independent graph map in type \(E_6\)), or modulo \(2a\) in twisted \(E_6\), where the graph map equals the \(a\)-th field power on finite points. Since \(F\) fixes the pair, the inner automorphisms in \(V_1\) are precisely those induced by \(N_{G_0}(\mathbf L,f)=L\) \cite[proof of Lemma~4.5]{RuhstorferJordan}.

In a \emph{regular embedding} \(\mathbf G\hookrightarrow\widetilde{\mathbf G}\) (into a connected reductive group with connected centre and the same derived group), \((Z(\widetilde{\mathbf G})\mathbf L)^F\) induces all outer diagonal automorphisms by Lang's theorem on \(\mathbf L\) and fixes the pair by invariance of Lusztig series under diagonal automorphisms of \(L\). Together with the representatives from \cite[Proposition~4.6]{RuhstorferJordan}, their images generate the outer stabilizer of \(e\); no faithful embedding of the representative group in the outer group is needed. As \(H\) stabilizes \(b_0\), hence \(e\), the inverse image \(H_L\) of \(V_1\) under conjugation on \(K\) satisfies \(H=KH_L\) and \(K\cap H_L=L/Z_0=: \overline L\). Put \(Z=Z(H)\); then \(Z\leq H_L\).

The automorphisms of \(K\) lift uniquely to \(G_0\). For a parabolic subgroup with Levi factor \(\mathbf L\) and unipotent radical \(\mathbf U\), let \(Y_{\mathbf U}\) be its Deligne--Lusztig variety \cite[\S2.2]{RuhstorferJordan}. By \cite[Lemma~2.23 and Theorems~2.27--2.28]{RuhstorferJordan}, the Bonnaf\'{e}--Dat--Rouquier Morita bimodule \(H_c^{\dim Y_{\mathbf U}}(Y_{\mathbf U},\mathcal O)f\) (compactly supported cohomology) for \(\mathcal O G_0e\) and \(\mathcal O Lf\) is invariant up to isomorphism under the simultaneous action of \(H_L\). The two \(Z_0\)-actions agree because diagonal central elements act trivially on the variety. On restricting to \(b_0\) and its corresponding block, the induced centre isomorphism identifies the central ideals generated by \(z-1\), \(z\in Z_0\). The equivalence thus descends to their quotient algebras, which are the blocks \(b\) and \(c\) of \(K\) and \(\overline L\), respectively, by the block correspondence for central \(p\)-quotients and that in Section~\ref{sec:reduction} for central \(p'\)-quotients. The quotient bimodule is still \(H_L\)-invariant up to isomorphism.

Put \(N=KZ\), \(L_1=\overline L Z\), and let \(b_1\) be the block of \(N\) covered by \(B\). Extend both actions on the bimodule by the central character of \(B\) on \(Z\); this is well defined since the two actions agree on \(Z(K)\). The resulting \(H_L\)-invariant Morita bimodule \(M\) relates \(b_1\) and a block \(c_1\) of \(L_1\).

Set \(Q=H/N\cong H_L/L_1\), \(n=\lvert Q\rvert\), and \(R=Z(\mathcal O N e_{b_1})\). The centre \(R\) is a finite \(\mathcal O\)-algebra and is complete local with residue field \(k\), since idempotents lift, a block is indecomposable, and \(k\) is algebraically closed. The pairs \((v,T)\), with \(v\in H_L\) and \(T\) an invertible \(\mathcal O\)-linear map intertwining the two actions on \(M\) with their conjugates by \(v\), form an extension \(E\) of \(H_L\) by \(R^\times\). The diagonal action embeds \(L_1\) as the normal subgroup \(\{(l,m\mapsto lml^{-1}):l\in L_1\}\) of \(E\), disjoint from the kernel. The quotient \(E_1=E/L_1\) is therefore an extension of \(Q\) by \(R^\times\).

As \(p\nmid n\), Hensel's lemma makes the \(n\)-th power map on \(R^\times\) surjective, with kernel the scalar roots of unity \(\mu_n\subseteq\mathcal O^\times\). Choose a normalized section of \(E_1\to Q\) with factor set \(\beta\), and put \(u(x)=\prod_{t\in Q}\beta(x,t)\). Multiplying the cocycle identity over \(t\) gives
\[
 \beta(x,y)^n=u(x)\,{}^xu(y)\,u(xy)^{-1}.
\]
Here \({}^x\) denotes the induced action of \(Q\) on \(R^\times\). Choose \(a(x)^n=u(x)\), with \(a(1)=1\), and multiply each section value by \(a(x)^{-1}\). Its new factor set takes values in \(\mu_n\). Since the intertwining maps are \(\mathcal O\)-linear, \(Q\) fixes these scalars; hence the adjusted section and \(\mu_n\) generate a finite central extension \(Q_1\) of \(Q\) by \(\mu_n\) inside \(E_1\).

The preimage \(\widehat H_L=E\times_{E_1}Q_1\) is a finite central extension of \(H_L\), with kernel \(\mu_n\) and the natural splitting over \(L_1\). Put \(A'=\mathcal O\widehat H_Le_{c_1}e_\lambda\), a sum of block algebras since \(c_1\) is invariant, where \(e_\lambda\) is the idempotent of the central character \(\lambda(z)=z^{-1}\) on \(\mu_n\). Identify \(C=\mathcal O L_1e_{c_1}\) with \(\mathcal O(L_1\times\mu_n)e_{c_1}e_\lambda\). On \(U=M\otimes_C A'\) define, for \(y\in N\), \(v\in H_L\) and a lift \(\hat v\),
\[
 yv(m\otimes a)=yT_{\hat v}(m)\otimes\hat v a.
\]
The intertwining identities give a well-defined tensor action satisfying the group law. It is independent of the lift: replacing \(\hat v\) by \(z\hat v\) multiplies the two tensor factors by \(z\) and \(z^{-1}\), respectively. The action is independent of the decomposition since \(T_l(m)=lml^{-1}\) for \(l\in L_1\). Thus \(\mathcal O He_{b_1}\) acts by right \(A'\)-module endomorphisms.

Choose coset representatives \(v_x\) for \(H_L/L_1\) and lifts \(\hat v_x\). The right \(C\)-module \(U=\bigoplus_x M\otimes_C C\hat v_x\) has each summand isomorphic to \(M\) via \(m\mapsto T_{\hat v_x}(m)\otimes\hat v_x\). Restriction to \(M\otimes 1\) gives \(\operatorname{End}_{A'}(U)\cong\operatorname{Hom}_C(M,U)\) as \(\mathcal O\)-modules. Since \(\operatorname{End}_C(M)\cong\mathcal O Ne_{b_1}\), the action maps each \(\mathcal O Ne_{b_1}v_x\) isomorphically onto the corresponding summand. Hence \(\mathcal O He_{b_1}\cong\operatorname{End}_{A'}(U)\). Extension of scalars preserves finitely generated projective generators, so this is a Morita equivalence. The block \(B'\) of \(\widehat H_L\) corresponding to \(B\) has \(k(B')=3\) and defect group order \(\lvert D\rvert\geqslant9\) (the largest elementary divisor of the Cartan matrix, \cite[p.~7]{SambaleBook}). Thus \(B'\) is a counterexample. The subgroup \(Z\times\mu_n\) is central of \(p'\)-order in \(\widehat H_L\) because \(Z\) acts identically on both sides of \(M\). Therefore
\[
 [\widehat H_L:O_{p'}(Z(\widehat H_L))]\leqslant[H_L:Z]<[H:Z],
\]
contrary to minimality. Therefore \(C(s)\) is contained in no proper Levi subgroup, and in particular \(s\) is \emph{quasi-isolated}: its full algebraic centralizer lies in no proper Levi subgroup.

\subsection{\texorpdfstring{Type \(E_6\) at \(p=3\)}{Type E6 at p=3}}
\label{sec:six}

Write \(\eta=1\) in the split case and \(\eta=-1\) in the twisted case. As the centre of \(G_0\) has order \(\gcd(3,q-\eta)\), the condition \(p\nmid\lvert Z(K)\rvert\) makes \(K\) simple. View \(D\) in the adjoint group \(\mathbf G_{\mathrm{ad}}\). The \(r\)-parts of the rational centralizer orders determine the centralizer dimensions, since the component groups and isogeny indices have \(r'\)-order. These dimensions are therefore constant on \(D^\#\). Equation~\eqref{eq:fixed-dim} gives \(3^j-1\leqslant78\), hence \(j\leqslant3\).

For nonidentity quasi-isolated \(s\), \cite[Table~3 and Proposition~4.3]{KessarMalle} gives the following cases, with root types of the algebraic Levi subgroups. Their Ennola duals (obtained by the formal substitution \(q\mapsto -q\) in the parametrization, as in Section~4 of that paper) have the same obstructions.
\[
\begin{array}{c|c|c|l}
\text{Case (Table 3)} & \text{Root type} & \text{Root count} & \text{Defect obstruction}\\ \hline
13 & \varnothing & 0 & \text{Rank after quotient} \geqslant5\\
14 & \varnothing & 0 & \text{Nonabelian}\\
15 & A_5 & 30 & \text{Cyclic}
\end{array}
\] In Case 13, \(3\mid q-\eta\) and a defect group of \(b_0\) contains the Sylow \(3\)-subgroup of a torus of order \((q-\eta)^6\); modulo the central subgroup of order three this has rank at least five, impossible. In Cases 14 and 15, \(3\nmid q-\eta\), so \(Z_0=1\). The defect groups are nonabelian in Case 14 and cyclic in Case 15: the latter are the central \(3\)-subgroups of the indicated Levi, whose connected centre has dimension one. The component group of the centre is a quotient of the centre of the derived group of type \(A_5\); the Frobenius acts on its \(3\)-part by \(\eta q\equiv-1\pmod3\), so the rational central \(3\)-subgroup lies in the connected centre. Thus Cases 14 and 15 are also impossible.

Hence \(b\) is unipotent (\(s=1\)) and nonprincipal by Lemma~\ref{lem:reduction}. By \cite[Proposition~8.3, Table~10 and proof of Proposition~8.4]{KessarMalle}, including the Ennola duals, the \(A_5\)-Levi case has cyclic defect. The remaining block \(b_0\) is labelled by the cuspidal unipotent character of a Levi subgroup of type \(D_4\), with \(3\mid q-\eta\) and \(v_3(q-\eta)=1\).

Put \(\widehat G=\mathbf G_{\mathrm{ad}}^F\), so \(\widehat G/K\cong C_3\). Every unipotent character of \(K\) extends to a unipotent character of \(\widehat G\) by \cite[Proposition~11.3.8]{DigneMichel}; hence \(b\) is \(\widehat G\)-invariant. Lemmas~\ref{lem:outer-action} and \ref{lem:cyclic-quotient} imply that its unique covering block \(\widehat b\) has abelian defect groups.

Let \(\pi:\mathbf G\to\mathbf G_{\mathrm{ad}}\) be the central isogeny and \((\mathbf L_0,\lambda_0)\) the pair labelling \(b_0\). The corresponding pair \((\mathbf M,\lambda)\), where \(\mathbf M=\pi(\mathbf L_0)\) and \(\lambda\circ\pi=\lambda_0\) on \(\mathbf L_0^F\), labels \(\widehat b\) (see \cite[proof of Proposition~8.4, p.~374]{KessarMalle}). Indeed, factor \(\pi\) as \(\mathbf G\hookrightarrow\widetilde{\mathbf G}\twoheadrightarrow\mathbf G_{\mathrm{ad}}\), where the regular embedding has trivial kernel and the second map has connected central kernel. Both maps thus satisfy the kernel hypothesis of \cite[Proposition~11.3.10]{DigneMichel}. The central isogeny preserves splitness for the cyclotomic factor; the correspondence of unipotent characters and Lusztig induction \cite[Definition~9.1.3 and Propositions~11.3.8, 11.3.10]{DigneMichel} preserves the corresponding cuspidality. The unipotent constituents with nonzero coefficients in the two Lusztig inductions correspond, so the pair labels the unique block \(\widehat b\) covering \(b\). Central \(3\)-defect, i.e. \(\lambda(1)_3=\lvert\mathbf M^F:Z(\mathbf M)^F\rvert_3\), is preserved: the degrees and Levi group orders are equal, their connected central tori are isogenous, and the centre component groups have order prime to three (type \(D_4\) derived groups).

By Enguehard's theorem \cite[Theorem~1.2(c) and Section~8.2, p.~372]{KessarMalle}, abelian defect of \(\widehat b\) requires \(N_{\widehat G}(\mathbf M,\lambda)/\mathbf M^F\) to have \(3'\)-order. But \(\pi\) embeds \(N_{G_0}(\mathbf L_0,\lambda_0)/\mathbf L_0^F\) in this quotient, by injectivity of unipotent pullback and \(\pi^{-1}(\mathbf M)=\mathbf L_0\). Its order is divisible by three by \cite[Proposition~8.3 and Table~10]{KessarMalle}, a contradiction.

\subsection{\texorpdfstring{Types \(E_7\) and \(E_8\) at \(p=3\)}{Types E7 and E8 at p=3}}
\label{sec:seven-eight}

For \(p=3\), inflate \(b\) and lift \(D\) to \(G_0\), retaining their notation. For \(s=1\), the nontrivial abelian defect groups are cyclic in \(E_8\) (the \(E_7\)-Levi entry in Table~10), and there are none in \(E_7\), by \cite[Propositions~8.3--8.4 and Table~10]{KessarMalle}. For nonidentity quasi-isolated \(s\), \cite[Lemma~5.2, Proposition~5.3 and Table~4]{KessarMalle} in type \(E_7\), and \cite[Lemma~6.6, Propositions~6.7 and 6.11, Table~6]{KessarMalle} in type \(E_8\), give \(D=Z(\mathbf M)^F_3\) with \(C_{\mathbf G}(D)=\mathbf M\), a Levi subgroup. Table~\ref{tab:levi-types} lists all these abelian-defect cases at \(p=3\) for \(q\equiv1\pmod3\); the Ennola duals for \(q\equiv-1\pmod3\) have the same geometric root types. For \(E_8(2)\), Proposition~6.11 explicitly covers the duals of Cases 12--17 of Table~6. The corrections in \cite[Remark~6.8 and Proposition~6.9, Tables~7 and 8]{KessarMalleJordan} leave these Levi types unchanged: Cases 7 and 11 of Table~4 each give two distinct blocks, and the reassignment of Harish-Chandra series in Cases 8--9 of Table~4 and 3--5 of Table~6 leaves the abelian-defect entries unchanged.

\begin{table}[htbp]
\centering
\caption{Quasi-isolated \(3\)-blocks with abelian defect. Case numbers and Levi root types are from \cite[Tables~4 and 6]{KessarMalle}; root counts and remaining pairs follow from these types and \eqref{eq:fixed-dim}.}
\label{tab:levi-types}
\begin{tabular}{c c c r c l}
\hline
Type & Source table, cases & Root type & \(m_0\) & \((\lvert\Phi\rvert-m_0)/2\) & Remaining \((j,m)\)\\
\hline
\(E_7\) & 4: 4, 16 & \(D_4\) & 24 & 51 & none\\
 & 4: 7, 11 & \(D_6\) & 60 & 33 & none\\
 & 4: 13 & \(A_1^2\) & 4 & 61 & none\\
 & 4: 18 & \(D_4A_1\) & 26 & 50 & none\\
\hline
\(E_8\) & 6: 5 & \(E_7\) & 126 & 57 & none\\
 & 6: 11, 17 & \(D_6\) & 60 & 90 & none\\
 & 6: 13 & \(A_3^2\) & 24 & 108 & \((2,78)\)\\
 & 6: 14 & \(D_7\) & 84 & 78 & \((3,132)\)\\
 & 6: 15 & \(A_1^4\) & 8 & 116 & \((2,66)\)\\
 & 6: 16 & \(D_4A_1\) & 26 & 107 & none\\
\hline
\end{tabular}
\end{table}

In these cases \(D\) is toral. Transitivity makes the \(r\)-parts of the centralizer orders constant on \(D^\#\), so the root counts \(m\) are equal. Equation~\eqref{eq:fixed-dim} requires \((3^j-1)/2\) to divide \((\lvert\Phi\rvert-m_0)/2\). For \(j=2,3,4\) the divisors are \(4,13,40\), and for larger \(j\) they exceed 120. The last column of Table~\ref{tab:levi-types} lists the resulting possibilities; none occurs in \(E_7\).

In \(E_8\), choose a maximal torus \(\mathbf T\) of \(\mathbf M\) (and of \(\mathbf G\)) and identify \(\mathbf T[3]\) with \(Y(\mathbf T)/3Y(\mathbf T)\) via a primitive cube root of unity. The Weyl-invariant integral form has determinant one when roots have squared length two. In every listed case the simple coroots of \(\mathbf M\) span a nondegenerate space \(V_0\) in \(Y(\mathbf T)/3Y(\mathbf T)\), since the Cartan determinants are powers of two. As \(D\leq Z(\mathbf M)\leq\mathbf T\), the common root equations give \(D\leq V_0^\perp\). Every automorphism of \(E_8(q)\) normalizing \(D\) is a product of an inner and a field automorphism \cite[3.2--3.6]{SteinbergAut}. Adjusting by \(\mathbf M\), which centralizes \(D\), makes it preserve \(\mathbf T\) and act on \(D\) by a Weyl isometry times a field scalar of square one modulo three. By Lemma~\ref{lem:quadratic} and transitivity, \(D\) is totally singular for \(Q(x)=(x,x)/2\). Since \(V_0^\perp\) is nondegenerate,
\[
 2j\leqslant 8-\operatorname{rank}\Phi(\mathbf M).
\]
For \(A_3^2\) (Case~13, \(j=2\)) and \(D_7\) (Case~14, \(j=3\)), the right-hand side is two and one, respectively, which is impossible. Only Case~15, with \(m=66\), remains. The affine diagram labels of weighted sum three for a nonidentity element in \(E_8\) have precisely one nonaffine node with highest-root coefficient two or three; deleting the labelled nodes yields root types \(D_7,E_7,A_8,E_6A_2\) \cite[Proposition~3.14(a) and Table~1]{Bonnafe}, of root counts \(84,126,72,78\), respectively. Thus \(m=66\) is impossible. These arguments depend only on the geometric root types and therefore apply also to the Ennola duals and to \(q=2\).

Sections~\ref{sec:reduction}--\ref{sec:classical} and \ref{sec:large-primes}--\ref{sec:seven-eight} exclude every possible type of \(K/Z(K)\) in Lemma~\ref{lem:reduction}. This completes the proof of Theorem~\ref{thm:main}.

% Bibliography generated by BibTeX8 using the accompanying AMSalpha-derived style.
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}